\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Cov}{\operatorname{Cov}}
\allowdisplaybreaks[2]

\PaperTitle{Deletion bounds for expected ranks in width-two posets}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{17 November 2026}
\hypersetup{pdftitle={Deletion bounds for expected ranks in width-two posets},
  pdfauthor={Robert Barritz}}

\begin{document}
\PaperTitleBlock
\begin{abstract}
We give two bounds on how deleting one element of a poset of width at most
two changes the expected ranks in a uniform linear extension. The sum of
the absolute rank changes is at most \(n-1\), where \(n\) is the size of the
original poset. With each expected rank divided by one more than the size
of its own poset, the sum is at most \((n-1)/(n+1)\).
These are the absolute-value strengthening of Aires and Kahn's deletion
conjecture and the printed normalized bound, both at width two. The proofs use
the number of legal reinsertion slots to compare the two extension laws.
A lattice-path coupling controls the signs of the rank changes, and
conditioning reduces a signed part of the comparison to maximal-element
deletions.
\end{abstract}
\PaperAssuranceStatus{Both bounds are provisional. AI reviewers examined
the analytic arguments underlying this draft, and exact checks corroborated
proof identities on posets through size five. The universal arguments still
need qualified mathematical examination or complete mechanical verification
of their essential steps, or a combination of the two. No qualified human mathematical examination or
proof-assistant verification is recorded.}

\section{Introduction}

The width of a poset is the maximum size of an antichain. For a finite
poset \(T\), let \(h_T(y)\) denote the expected one-based rank
of \(y\) in a uniformly chosen linear extension of \(T\), and write
\(H_T(y)=h_T(y)/(|T|+1)\). When an element is deleted, the ranks change
because the extension gets shorter and because deletion alters the
distribution on extensions. Aires and Kahn asked for bounds on the total
changes in these expected ranks in Conjecture 12.5 of \cite{AK}. They also
remarked that the positive-part bound in part (a) might still hold with
absolute values.

\begin{theorem}\label{thm:main}
Let \(P\) be an \(n\)-element poset of width at most two, \(x\in P\), and
\(Q=P-x\) with the induced order. Then
\begin{align}
 \sum_{y\in Q}|h_P(y)-h_Q(y)| &\le n-1,\label{eq:raw-main}\\
 D(P,x):=\sum_{y\in Q}|H_P(y)-H_Q(y)|
 &\le \frac{n-1}{n+1}.\label{eq:norm-main}
\end{align}
\end{theorem}

Deleting the minimum of a chain makes every surviving rank drop by one,
so \eqref{eq:raw-main} is sharp. The width hypothesis in
Theorem~\ref{thm:main} allows all deletions, including in indecomposable posets.

The two proofs share a rank comparison from a coupling of monotone paths.
For \eqref{eq:raw-main}, the comparison places all negative rank changes
on one chain before \(x\). We condition on the position of the next
element of that chain and use a covariance sign to average local
maximal-element deletions. For \eqref{eq:norm-main}, two estimates cover
complementary ranges of \(\bar w\), the mean number of legal reinsertion
slots in the projection of a uniform \(P\)-extension, defined in
\eqref{eq:meanwindow}. For small \(\bar w\), a coupling conditioned on
window tails bounds the excess of raw rank changes outside \([0,1]\).
For large \(\bar w\), the proof uses cancellation before taking absolute
values and averages the comparison with its order dual. The forward and
reverse prefix sizes sum to \(n+W\), where \(W\) is the number of legal
slots in the projected extension. Their average contribution retains a
saving governed by \(\bar w-1\).

\section{Reinsertion and rank signs}\label{sec:signs}

For a linear extension \(g\) of \(Q\), let \(W(g)\) be the number of slots
in which \(x\) can be inserted legally. Every predecessor of \(x\) in \(P\)
lies before every successor of \(x\) in \(g\), by transitivity. Thus \(W\ge1\),
with the end slots included when there are no predecessors or successors.
An extension of \(P\) is uniquely a pair consisting of \(g\) and a legal
slot. Its projection to \(Q\) therefore has weight
\(W(g)/\E_Q W\) relative to the uniform law on extensions of \(Q\).
Conditional on the projected extension, the slot is uniform.
Fathi gives the corresponding completion and shifted-rank identities
in a study of balanced comparisons \cite[Propositions 5.1 and 5.4]{FathiGold}.
Write \(\E_Q\) and \(\E_P\) for expectations over the two uniform
extension laws. In particular, with \(W\) evaluated on the projection under \(P\),
\begin{equation}\label{eq:meanwindow}
 \E_P W=\frac{\E_Q W^2}{\E_Q W}=:\bar w.
\end{equation}
For example, let \(P\) consist of a chain \(a<x<c\) and an isolated element
\(b\). The three extensions of \(Q\) place \(b\) before \(a\), between \(a,c\),
or after \(c\). Their insertion counts are \(1,2,1\), so their projected
probabilities from \(P\) are \(1/4,1/2,1/4\).

The two-chain path representation is classical, as is its use with
monotone coupling \cite[Section 3]{FW}. Fathi also uses common-quantile
updates for bounded path laws \cite[p.~60]{FathiEarly} \cite[Appendix A]{FathiGold}.
We give the bounded comparison needed for deletion. For vectors of integer bounds \(l,u\), consider the
nondecreasing vectors \(z\) with \(l_j\le z_j\le u_j\) for all \(j\).
In a nonempty domain one may replace each lower bound by the running
maximum and each upper bound by the minimum of all upper bounds to its
right, including its own. The domain is unchanged and both lists become
nondecreasing. In particular the tightened lower vector is the least
state.

Use a uniformly chosen coordinate \(j\) and replace \(z_j\) by a uniform
integer in its allowable interval given all other coordinates. The interval
has endpoints \(\max(l_j,z_{j-1})\) and \(\min(u_j,z_{j+1})\), omitting
absent neighbours. The uniform law on the domain is stationary, since the
update resamples the exact conditional distribution. The chain is
irreducible. From any state one can lower the coordinates successively
from left to right to the tightened lower vector. Each lowering is legal
and has positive probability, and each such move can be reversed.

For a uniform integer interval \([a,b]\) the update at a uniform
\(t\in[0,1)\) is \(a+\lfloor t(b-a+1)\rfloor\).
This is nondecreasing separately in \(a,b\), and shifting both endpoints
by an integer shifts the update by that integer. Suppose the bounds
of two nonempty domains are ordered componentwise, with corresponding
bounds at most an integer \(c\ge0\) apart. Include a third
domain given by translating the first by \(c\). Start the three chains at
their ordered least states and use the same coordinate and quantile at
each update. Maxima and minima preserve the order of interval endpoints,
so the three states stay ordered. The third state stays the translate of
the first. The finite joint chain has a stationary law on the states
reachable from this initialization, for example by taking a subsequential
limit of Cesàro averages. Each component follows its own update kernel,
so each marginal of the stationary joint law is stationary for that kernel
and hence uniform by uniqueness. This yields a coupling with the higher-domain coordinates
between the lower-domain coordinates and their translates by \(c\).

\begin{lemma}[Raw rank signs]\label{lem:signs}
Partition \(P\) into chains \(A=(a_1<\cdots<a_r)\) and
\(B=(b_1<\cdots<b_s)\) with \(x=a_i\).
For \(\Delta_y=h_P(y)-h_Q(y)\) one has
\[
 \Delta_{a_k}\le0\quad(k<i),\qquad
 \Delta_{a_k}\ge1\quad(k>i),\qquad
 0\le\Delta_{b_j}\le1\quad(1\le j\le s).
\]
\end{lemma}

\begin{proof}
Dilworth's theorem supplies a partition into at most two chains.
Encode an extension of \(P\) by the counts \(z_j\) of \(A\)-elements
before \(b_j\). The permissible vectors are exactly the nondecreasing
ones with
\[
 L_j=\max(\{k:a_k<b_j\}\cup\{0\})\le z_j\le
 U_j=\min(\{k-1:b_j<a_k\}\cup\{r\}).
\]
The bounds enforce every cross-chain relation, and the counts determine
the interleaving uniquely. The law is therefore uniform on the domain.
The forced initial segment before \(b_j\) has \(L_j\) elements and the
largest permitted initial segment has \(U_j\) elements. Deleting \(a_i\)
from each initial segment shows that the two bounds in \(Q\) become
\(t-\mathbf 1_{\{t\ge i\}}\) at \(t=L_j,U_j\). This also covers deletion
at a forced endpoint. The two domains have bounds ordered within one,
so the coupling above gives \(z'_j\le z_j\le z'_j+1\) for the
uniform \(Q\) and \(P\) counts.

The ranks of \(b_j\) are \(j+z'_j\) and \(j+z_j\). For \(a_k\) in \(P\)
the rank is \(k+\#\{j:z_j<k\}\). If \(k<i\), then
\(\{j:z_j<k\}\subseteq\{j:z'_j<k\}\) and the chain index in \(Q\)
is still \(k\). If \(k>i\), its \(Q\) index is \(k-1\), and
\(\{j:z'_j<k-1\}\subseteq\{j:z_j<k\}\).
Taking expectations gives the three assertions. For an empty \(B\) the
same comparisons follow from the chain indices alone.
\end{proof}

\section{Maximal deletion}\label{sec:max}

\begin{lemma}\label{lem:max}
Let \(T\) be a finite \(m\)-element poset, \(x\) maximal, and \(T'=T-x\).
Then \(H_T(y)\le H_{T'}(y)\) for every \(y\in T'\), and
\begin{align}
 D(T,x)&=H_T(x)-\tfrac12,\label{eq:maxnorm}\\
 \sum_{y\in T'}|h_T(y)-h_{T'}(y)|&\le h_T(x)-1.\label{eq:maxraw}
\end{align}
\end{lemma}

\begin{proof}
The order polytope of \(T\) consists of the points of \([0,1]^T\) with
\(t_z\le t_y\) whenever \(z<y\). It is partitioned up to null boundaries
into equal-volume simplices indexed by linear extensions. On the simplex
of an extension the coordinate of rank \(k\) has the distribution of the
\(k\)-th order statistic of \(m\) independent uniforms on \([0,1]\).
Its expectation is \(k/(m+1)\). Thus \(H_T\) is the uniform coordinate
mean on this polytope.

On the order polytope of \(T'\) put \(q(t)=\max_{z<x}t_z\), with empty
maximum zero. The fibre in the \(x\) coordinate in the polytope of \(T\)
has length \(1-q(t)\). The uniform law on the order polytope of \(T'\)
has \(\Cov(t_y,q(t))\ge0\). Indeed, its intersection with the grid
\(\{0,1/M,\ldots,1\}^{T'}\) is closed under coordinatewise min and max,
hence is a distributive lattice. The uniform weights satisfy the lattice
condition of finite FKG with equality, and \(t_y,q\) are increasing
\cite[Proposition 1]{FKG}. The grid averages converge to the volume averages:
the polytope is full-dimensional, its boundary lies in finitely many
hyperplanes, and the functions and their product are bounded and
continuous on the cube. Dividing by the positive mean fibre length yields
\(H_T(y)=\E[t_y(1-q)]/\E[1-q]\le H_{T'}(y)\), where the expectations are
under the uniform polytope law for \(T'\).

The sum of normalized mean ranks in any \(j\)-element poset is \(j/2\).
Given the coordinatewise sign, subtracting these sums on survivors yields
\eqref{eq:maxnorm}. Also
\(h_T(y)-h_{T'}(y)=(m+1)(H_T(y)-H_{T'}(y))+H_{T'}(y)\).
The sum of absolute values is consequently at most
\[
 (m+1)(H_T(x)-\tfrac12)+\tfrac{m-1}{2}=h_T(x)-1.
\]
When \(m=1\) both conclusions are immediate from the empty sums.
\end{proof}

\section{Conditioning on the next chain element}\label{sec:absolute}

Fix the chain partition from Lemma~\ref{lem:signs}. The case \(n=1\) has
empty sums. In the rest of the proof assume \(n\ge2\). The arguments
allow \(B\) to be empty, in which case every \(B\)-count is zero.

For a projected extension of \(Q\), let \(L\) and \(R\) be the numbers of
\(B\)-elements before \(a_{i-1}\) and \(a_{i+1}\), respectively. Use
\(L=0\) when \(i=1\) and \(R=s\) when \(i=r\). Put
\[
 \ell_0=\max(\{j:b_j<x\}\cup\{0\}),\qquad
 u_0=\min(\{j-1:x<b_j\}\cup\{s\}).
\]
The legal values of the number of \(B\)-elements before the inserted
\(x\) are the integers from \(\max(L,\ell_0)\) through \(\min(R,u_0)\).
Each value specifies one slot, since \(x\) must follow the whole
\(A\)-prefix and precede the whole \(A\)-suffix. In particular,
\begin{equation}\label{eq:slots}
 W=\min(R,u_0)-\max(L,\ell_0)+1.
\end{equation}

Let \(\rho\) be the law of \(R\) under uniform \(Q\). For a feasible
\(R=u\) with an anchor \(a_{i+1}\), the prefix consists of
\(a_1,\ldots,a_{i-1},b_1,\ldots,b_u\). A relation across the prefix,
anchor and suffix blocks must point forward, since a backward relation
would contradict feasibility. Incomparable pairs impose no constraints.
Thus every prefix extension and every suffix extension concatenate
with the fixed anchor between them. The uniform conditional law is the
product of the two uniform extension laws. If the anchor is absent,
\(u=s\), the prefix is all of \(Q\), and the suffix is empty.

For \(k<i\), let \(Y_k\) count \(B\)-elements before \(a_k\). The prefix
law is uniform on nondecreasing \(Y\) with
\(\alpha_k\le Y_k\le\min(\beta_k,u)\), where the fixed flags
\(\alpha_k,\beta_k\) come from the original cross-chain relations.
Specifically, \(\alpha_k=\max(\{j:b_j<a_k\}\cup\{0\})\) and
\(\beta_k=\min(\{j-1:a_k<b_j\}\cup\{s\})\). Each \(a_k\) with \(k<i\)
precedes \(x\), so it precedes the first \(B\)-successor of \(x\) if
there is one. Hence \(\beta_k\le u_0\), also when \(u_0=s\). If
\(i<r\), each \(B\)-predecessor of \(x\) precedes \(a_{i+1}\) by
transitivity, so \(u\ge\ell_0\). If \(i=r\), the convention \(u=s\)
gives \(u\ge\ell_0\) directly. Let \(S(Y)=\sum_{k<i}Y_k\),
\(\bar S(u)=\E_Q[S\mid R=u]\), and \(m(u)=\E_Q[W\mid R=u]\).
The law \(\eta\) of \(R\) under \(P\) weights \(\rho\) by
\(m/\E_\rho m\), and the conditional law of \(Y\) under \(P\)
weights its uniform prefix law by \(W/m(u)\).

Both \(\bar S(u)\) and \(m(u)\) are nondecreasing on the support of
\(\rho\). For \(u<u_0\), raising the cap by one raises each upper flag
by zero or one. The coupling of Section~\ref{sec:signs} raises all
prefix coordinates by zero or one. In \eqref{eq:slots} the upper
endpoint then rises by one, and the lower endpoint rises by zero or one
since \(L\) is the last prefix coordinate, or the constant zero.
Thus \(S\) and \(W\) cannot decrease. For \(u\ge u_0\) the prefix
flags and both slot formulas are constant as functions of the cap,
using \(\beta_k\le u_0\). This comparison can pass through any intermediate
cap even if it has no full suffix completion. The prefix domains are
nested and stay nonempty after the smaller feasible cap. The argument
also applies to an empty prefix, for which \(S=0\).

Let \(N=\sum_{k<i}(-\Delta_{a_k})\), and let
\(N_u=\E_Q[S\mid R=u]-\E_P[S\mid R=u]\).
The chain indices in the prefix agree in \(Q\) and \(P\). Averaging the
conditional means and using the formula for \(\eta\) gives
\begin{equation}\label{eq:mixture-raw}
 N=\E_\eta N_u-\frac{\Cov_\rho(\bar S(R),m(R))}{\E_\rho m(R)}
 \le \E_\eta N_u .
\end{equation}
The last sign follows because twice the covariance is the expected
product of the differences of the two functions at two independent
draws from \(\rho\).

Put \(v=\min(u,u_0)\), and let \(C_u\) be the induced poset on
the two initial segments \(a_1,\ldots,a_i\) and \(b_1,\ldots,b_v\).
It has size \(K_f(u)=i+v\), with \(x\) maximal. If \(u>u_0\),
the elements \(b_{v+1},\ldots,b_u\) are above \(x\) and every earlier
\(A\)-element, by transitivity, and above every retained \(B\)-element
by the chain order. They therefore form a fixed ordinal tail of the
prefix, also after deleting \(x\). For \(v=u\) this tail is empty.

All predecessors of \(x\) lie in \(C_u-x\). The \(A\)-predecessors
are there by construction, and the \(B\)-predecessors are there since
\(\ell_0\le u\) and \(\ell_0\le u_0\). The latter inequality follows
because every \(B\)-predecessor of \(x\) precedes every \(B\)-successor
of \(x\). Within the prefix every successor of \(x\) belongs to the
\(B\)-tail. All other successors are the anchor or lie in the suffix.

Consequently any extension of \(C_u\) can be followed by the tail,
the anchor if present, and any extension of the induced suffix. The
relations not involving \(x\) are respected by the cut for \(Q\), and
the predecessor and successor conditions just checked enforce every
relation involving \(x\). Conversely, a \(P\)-extension with \(R=u\)
splits uniquely into these blocks: \(x\) belongs before the anchor
if it exists and before the whole tail. For \(Q\) the same blocks use
\(C_u-x\) in place of \(C_u\). The uniform conditional laws are thus
products of the uniform laws on the blocks. In particular the local
mean rank \(h_u\) of \(x\) in \(C_u\) satisfies
\(\E_\eta h_u=h_P(x)\).

Apply Lemma~\ref{lem:signs} within \(C_u\). All negative raw changes
are on the \(A\)-prefix, with total \(N_u\). The sum of the signed
survivor changes is \(K_f(u)-h_u\), since each extension has a fixed
rank total. Lemma~\ref{lem:max} gives
\[
 K_f(u)-h_u+2N_u\le h_u-1,\qquad
 N_u\le h_u-\frac{K_f(u)+1}{2}.
\]
Since \(h_u\le K_f(u)\), also \(2N_u\le h_u-1\). Combining this with
\eqref{eq:mixture-raw} gives \(2N\le h_P(x)-1\). Globally the signed
survivor sum is \(n-h_P(x)\). Adding \(2N\) gives the sum of the
absolute changes, which is at most \(n-1\), proving
\eqref{eq:raw-main}. For later use retain the stronger inequality
\begin{equation}\label{eq:strong-raw}
 N\le h_P(x)-\tfrac12(\E_P K_f+1),
\end{equation}
where \(K_f=i+\min(R,u_0)\) on the projected extension.

\section{Small insertion windows}\label{sec:small}

Define
\[
 M=\sum_{k>i}(\Delta_{a_k}-1),\qquad
 K=\sum_{y\in Q}\operatorname{dist}(\Delta_y,[0,1])=N+M,
\]
where the equality follows from the rank signs. In a uniform \(Q\)
extension \(g\), put \(T(g)=\sum_{k>i}g(a_k)-\sum_{k<i}g(a_k)\).
Insertion leaves the prefix \(A\)-ranks fixed and adds one to the
suffix \(A\)-ranks. Their mean changes after these deterministic
increments are the covariances of \(W\) with the \(Q\)-ranks, divided
by \(\E_Q W\), by the reinsertion law. The signs give
\begin{equation}\label{eq:area}
 K=\frac{\Cov_Q(W,T)}{\E_Q W}.
\end{equation}

For the coupling, use \(B\)-counts as in Section~\ref{sec:absolute},
now on the whole surviving \(A\)-chain. The vector \(Y\) lists the
number of \(B\)-elements before each surviving \(A\)-element, in order.
It has \(i-1\) prefix rows and \(r-i\) suffix rows. When those sides
are present, \(L=Y_{i-1}\) and \(R=Y_i\) are the rows adjacent to the
deletion. For a missing side, use the endpoints in \eqref{eq:slots}.

\begin{lemma}[Window-tail coupling]\label{lem:tail}
For an integer \(\kappa\ge2\) with \(\Prb_Q(W\ge \kappa)>0\), write \(\delta=\kappa-1\).
There is a coupling of the uniform \(Q\) path \(Y\) with a path
\(Z\) of law \(Q\) conditioned on \(W\ge \kappa\) such that
\[
 -\delta\le Z_j-Y_j\le0\text{ on prefix rows},\qquad
 0\le Z_j-Y_j\le \delta\text{ on suffix rows}.
\]
Here a row is the \(B\)-count before a surviving \(A\)-element, with
the rows ordered as in \(Q\).
\end{lemma}

\begin{proof}
By \eqref{eq:slots}, the event is equivalent to the four inequalities
\[
 L\le u_0-\delta,\qquad R\ge\ell_0+\delta,\qquad R-L\ge \delta,\qquad
 u_0-\ell_0\ge \delta .
\]
Indeed, requiring both \(R\) and \(u_0\) to be at least as large as
both \(L+\delta\) and \(\ell_0+\delta\) is exactly the condition
\(\min(R,u_0)\ge\max(L,\ell_0)+\delta\).
The conditioned domain caps every prefix row at \(u_0-\delta\), floors
every suffix row at \(\ell_0+\delta\), and inserts a gap \(\delta\) between the
adjacent rows across the cut. The cap and floor extend to all rows
on their respective sides by monotonicity. If the prefix is absent,
\(L=0\) and \(R\ge\ell_0+\delta\) implies the gap condition.
If the suffix is absent, \(R=s\) and \(L\le u_0-\delta\) implies it.
When both sides are absent \(T=0\) and the coupling concerns empty vectors.

Return to the example \(a<x<c\) with \(b\) isolated. In \(Q\), the
extensions \(bac,abc,acb\) give the pairs of counts
\((1,1),(0,1),(0,0)\) before \(a,c\), respectively. Here \(L,R\)
are those two counts, \(\ell_0=0\), and \(u_0=1\).
At \(\kappa=2\), the gap condition \(R-L\ge1\) leaves only the path
\((0,1)\). Pairing it with the three uniform paths gives displacements
\((-1,0),(0,0),(0,1)\), respectively. The prefix count can fall
by one and the suffix count can rise by one.

In general, start both chains at any path in the conditioned domain
and use the same coordinate and uniform quantile. Compare the two feasible
intervals at an update assuming the stated bounds on \(Z-Y\).
When both sides are present, let \(\mathrm{left}\) and \(\mathrm{right}\)
denote the last prefix row and first suffix row. The gap changes the
neighbour contributions to the two update intervals:
\[
\begin{array}{c|ccc}
 & \text{Unconditioned} & \text{Conditioned} & \text{Difference}\\ \hline
 \text{Prefix upper-neighbour term} & Y_{\rm right} & Z_{\rm right}-\delta & [-\delta,0]\\
 \text{Suffix lower-neighbour term} & Y_{\rm left} & Z_{\rm left}+\delta & [0,\delta]
\end{array}
\]
The intervals in the last column follow from the displacement
bounds on the opposite side. Same-side neighbours already move
in the required direction by at most \(\delta\). By transitivity, the
original prefix upper flags are at most \(u_0\), so imposing the cap
moves them by values in \([-\delta,0]\). The original suffix lower flags
are at least \(\ell_0\), so imposing the floor moves them by values
in \([0,\delta]\). The other flags stay fixed. When a side is absent,
only the cap or floor on the remaining side is needed.
Taking maxima and minima to form the endpoints preserves these bounds.
The quantile's monotonicity and translation property then preserve the
signed displacement inequalities for each updated row.

Subtracting \(\delta\) from all conditioned suffix rows transforms their
gap constraint into the usual nondecreasing condition. After tightening
the flags by running maxima and future minima, its heat-bath chain is
irreducible by the argument in Section~\ref{sec:signs}. Translation
takes the conditional intervals and their updates to those on the
transformed domain. Both update kernels therefore have unique uniform
stationary laws on their own domains. Take a stationary law of the finite
joint chain on its reachable states as before. Each component follows its
own kernel, so each marginal of this law is stationary for that kernel
and hence uniform. The maintained bounds on \(Z-Y\) hold on its support.
\end{proof}

The chain-index parts of \(T\) are constant, so for each integer
\(\kappa\ge2\) with \(\Prb_Q(W\ge \kappa)>0\) the coupling gives
\[
 0\le \E_Q[T\mid W\ge \kappa]-\E_Q T\le(r-1)(\kappa-1).
\]
Expand \(W=1+\sum_{\kappa\ge2}\mathbf1_{\{W\ge\kappa\}}\) in the
covariance. The constant term contributes zero. For
\(A_\kappa=\{W\ge\kappa\}\) and \(p_\kappa=\Prb_Q(A_\kappa)\),
\[
 \Cov_Q(\mathbf1_{A_\kappa},T)
 =\E_Q[T\mathbf1_{A_\kappa}]-p_\kappa\E_Q T.
\]
This vanishes when \(p_\kappa=0\). For \(p_\kappa>0\), the first term
is \(p_\kappa\E_Q[T\mid A_\kappa]\), so summing gives
\[
 \Cov_Q(W,T)=
 \sum_{\substack{\kappa\ge2\\ p_\kappa>0}}
 p_\kappa\bigl(\E_Q[T\mid W\ge\kappa]-\E_Q T\bigr).
\]
The sum of \(p_\kappa(\kappa-1)\) equals
\(\E_Q[W(W-1)]/2\), by taking expectations in
\(\sum_{\kappa=2}^{W}(\kappa-1)=W(W-1)/2\).
Applying the coupling bound term by term and using
\eqref{eq:area} and \eqref{eq:meanwindow} gives
\begin{equation}\label{eq:area-bound}
 K\le\frac{(r-1)\E_Q[W(W-1)]}{2\E_Q W}
 =\frac{(r-1)(\bar w-1)}2.
\end{equation}

For \(t\in[0,1]\), clipping \(z\) to \([0,1]\) shows that
\(|z-t|\le \operatorname{dist}(z,[0,1])+\max(t,1-t)\).
Since \((n+1)(H_P(y)-H_Q(y))=\Delta_y-H_Q(y)\), we obtain
\[
 (n+1)D(P,x)\le K+\sum_{y\in Q}\max(H_Q(y),1-H_Q(y)).
\]
The convex function \(\phi(t)=\max(t,1-t)\) satisfies
\(\phi(H_Q(y))\le\E_Q\phi(g(y)/n)\) by Jensen. The ranks in every
extension \(g\) are \(1,\ldots,n-1\). Thus the last sum is at most
\(\sum_{j=1}^{n-1}\phi(j/n)\). Splitting this sum at \(n/2\) gives
\(3n/4-1\) for even \(n\) and \(3n/4-1+1/(4n)\) for odd \(n\).
Both are at most \(3(n-1)/4\). If \(\bar w\le3/2\),
\eqref{eq:area-bound} gives \(K\le(n-1)/4\), which proves
\eqref{eq:norm-main} in this range.

\section{Large insertion windows}\label{sec:large}

\subsection{Cancellation of the change in mixture law}

Again condition on \(R=u\) and retain \(\rho,\eta,m\) from
Section~\ref{sec:absolute}. Write \(h_{P,u},h_{Q,u}\) for the conditional
mean ranks in the whole posets and define \(H_{P,u}=h_{P,u}/(n+1)\),
\(H_{Q,u}=h_{Q,u}/n\). These denominators are fixed across the
conditioning. Put
\[
 \lambda_y=\E_\eta[H_{P,R}(y)-H_{Q,R}(y)],\qquad
 \gamma_y=\E_\eta H_{Q,R}(y)-\E_\rho H_{Q,R}(y).
\]
Then \(H_P(y)-H_Q(y)=\lambda_y+\gamma_y\) on \(Q\).

To determine the sign of \(\gamma_y\), encode a conditional \(Q\)
extension by all its \(B\)-counts along \(A\). If the anchor exists,
fix its row to \(u\), cap all preceding upper bounds at \(u\), and
floor all following lower bounds at \(u\). These flags describe the
conditional domain exactly, with uniform law. Increasing \(u\)
increases these bounds, including the two bounds on the anchor row.
The coupling of Section~\ref{sec:signs} orders the conditional
vectors. In detail, for two feasible values the difference between
corresponding flags is between zero and the difference in anchor
values, and tightening the flags preserves these comparisons.
Thus the conditional mean rank of every \(A\)-element increases
weakly with \(u\), while that of every \(B\)-element decreases weakly.
The latter follows because the number of \(A\)-elements before \(b_j\)
is the number of rows with \(B\)-count less than \(j\). If the anchor
is absent, the law of \(R\) is a point mass and every \(\gamma_y=0\).
In all cases \(\gamma_y\ge0\) on \(A\) and \(\gamma_y\le0\) on \(B\),
by the scalar covariance comparison with the nondecreasing \(m(u)\).
Also \(\sum_{y\in Q}\gamma_y=0\), since the sum of conditional \(Q\)
ranks is fixed.

On the \(A\)-prefix, the global normalized change is nonpositive by
Lemma~\ref{lem:signs} and the formula
\((n+1)(H_P-H_Q)=\Delta-H_Q\). Therefore \(\lambda_y\le-\gamma_y\)
there and \(|\lambda_y+\gamma_y|=|\lambda_y|-\gamma_y\).
On the \(A\)-suffix, conditional on \(R=u\), the suffix extension
and the anchor have ranks in \(P\) exactly one greater in expectation
than in \(Q\). The reinsertion count depends only on the prefix
and the fixed anchor, so the suffix order retains its uniform conditional
law by the factorization in Section~\ref{sec:absolute}. Consequently
\((n+1)(H_{P,u}-H_{Q,u})=1-H_{Q,u}>0\) on that side, and both
\(\lambda_y,\gamma_y\) are nonnegative. On \(B\) use the triangle
inequality, so the cost there is \(-\gamma_y\). On each \(A\)-suffix
element, the conditional raw shift is one, so the excess over one
in the global raw shift is
\(\Delta_y-1=\E_\eta h_{Q,R}(y)-\E_\rho h_{Q,R}(y)=n\gamma_y\).
Here \(n\) comes from the denominator of \(H_{Q,u}\).
Summing the corrections to \(\sum_{y\in Q}|\lambda_y|\) gives an
upper bound on the extra cost:
\[
 -\sum_{k<i}\gamma_{a_k}+\sum_{k>i}\gamma_{a_k}-\sum_{y\in B}\gamma_y
 =2\sum_{k>i}\gamma_{a_k}=\frac{2M}{n}.
\]
The first equality uses \(\sum_{y\in Q}\gamma_y=0\).
When the anchor law is a point mass, \(\gamma=0\) and the same identity
has zero cost. Thus, with
\(D_{\rm cond}(u)=\sum_{y\in Q}|H_{P,u}(y)-H_{Q,u}(y)|\),
\begin{equation}\label{eq:forward}
 D(P,x)\le \E_\eta D_{\rm cond}(R)+2M/n.
\end{equation}
The expected conditional distance bounds the sum of absolute
conditional averages by the triangle inequality.

\subsection{Maximal-element reserve and dual averaging}

First consider any ordinal sum \(P=C\oplus S\), meaning that every
element of \(C\) precedes every element of \(S\), with \(x\in C\).
Let \(m=|C|\), \(q=n-m\), and \(C'=C-x\). On \(C'\) the normalized
difference is
\[
 \frac{m+1}{n+1}(H_C-H_{C'})
 +\frac{q}{n(n+1)}H_{C'}.
\]
On \(S\) it is \((q+1-h_S(y))/(n(n+1))\), which is nonnegative.
Use the triangle inequality on \(C'\) and sum. Since
\(\sum_{C'}H_{C'}=(m-1)/2\) and
\(\sum_{S}(q+1-h_S)=q(q+1)/2\), the extra terms sum to
\(q/(2(n+1))\). Hence
\begin{equation}\label{eq:ordinal}
 D(P,x)\le\frac{m+1}{n+1}D(C,x)+\frac{n-m}{2(n+1)} .
\end{equation}
Empty factors are interpreted by empty sums.

By the product bijection in Section~\ref{sec:absolute}, at \(R=u\)
the conditional \(P,Q\) rank laws equal those of \(C_u\oplus S_u\) and
\((C_u-x)\oplus S_u\). Here \(S_u\) is the ordinal sum of the fixed
\(B\)-tail, the singleton anchor when present, and the induced suffix,
with empty blocks omitted. The ordinal sum models the order of the blocks
imposed by the conditioning. With
\(C_n=(n-1)/(2(n+1))\), use \eqref{eq:ordinal} and
\(D(C_u,x)=h_u/(K_f(u)+1)-1/2\) from Lemma~\ref{lem:max} to obtain
\begin{equation}\label{eq:reserve}
 D_{\rm cond}(u)\le C_n-\frac{K_f(u)-h_u}{n+1}.
\end{equation}
The difference \(K_f(u)-h_u\) is the mean number of prefix elements
after \(x\) in the truncated conditional prefix. It remains in the
bound when we take expectations.

Use a superscript \(*\) for order duals. Reversing a linear extension
takes raw mean rank \(h_T\) to \(|T|+1-h_T\) and normalized mean
rank to \(1-H_T\). Thus \(D\) is invariant, and the dual \(N^*\)
and \(M^*\) are \(M\) and \(N\), respectively. Equations
\eqref{eq:forward} and \eqref{eq:reserve} therefore also apply in
the reverse direction with excess term \(2N/n\). To add the
reserves, evaluate both conditional prefix sizes on the same
uniform \(P\) extension. Its projection has \(L,R\) as in
\eqref{eq:slots}. In forward order there are \(i\) elements of \(A\)
through \(x\) and exactly \(\min(R,u_0)\) elements of \(B\) in the
truncated prefix. The size is exactly \(K_f=i+\min(R,u_0)\) by
the construction of \(C_u\). In the dual, the next \(A\)-element is
the original predecessor, so its \(B\)-count in reversed order is
\(s-L\). The dual cap is \(s-\ell_0\), and the corresponding size is
\[
 K_b=r-i+1+\min(s-L,s-\ell_0)
     =r-i+1+s-\max(L,\ell_0).
\]
These formulas include missing neighbours with the same boundary
conventions. Thus \(K_f+K_b=n+W\) by \eqref{eq:slots}, and
\(h_{P^*}(x)=n+1-h_P(x)\).

Substituting \eqref{eq:reserve} in \eqref{eq:forward} gives a bound
with reserve \((\E_P K_f-h_P(x))/(n+1)\). The dual gives one with
reserve \((\E_P K_b-h_{P^*}(x))/(n+1)\). Both expectations use the
same uniform \(P\)-extension, read in forward or reverse order.
The two reserve numerators satisfy
\[
 \E_P(K_f+K_b)-h_P(x)-h_{P^*}(x)
 = (n+\bar w)-(n+1)=\bar w-1
\]
by \eqref{eq:meanwindow} and the pointwise size identity.
Averaging divides this sum by \(2(n+1)\). The two excess terms
\(2M/n\) and \(2N/n\) average to \((N+M)/n\). Thus
\begin{equation}\label{eq:avg}
 D(P,x)\le C_n-\frac{\bar w-1}{2(n+1)}+\frac{N+M}{n}.
\end{equation}
The stronger raw estimate \eqref{eq:strong-raw} in each direction gives
\[
 N+M\le h_P(x)+h_{P^*}(x)-\tfrac12(\E_P(K_f+K_b)+2)
       =\frac{n-\bar w}{2}.
\]
This uses the same prefix-size identity with the mean size
\(\bar w\) from the \(P\) projection. It bounds a different term
in \eqref{eq:avg}, the excess \(N+M\).
Inserting it in \eqref{eq:avg}, the resulting upper bound minus
\((n-1)/(n+1)\) is
\[
 \frac{3n-(2n+1)\bar w}{2n(n+1)}.
\]
Hence the large-window argument proves \eqref{eq:norm-main} for
\(\bar w\ge3n/(2n+1)\). This threshold lies below \(3/2\), so the two
ranges cover every deletion. In particular, a constant one-slot window
is included by the small-window argument.

\section{Scope, further extensions, and assurance}

\subsection{Related work and scope}
For a poset with exactly two minima, let \(x\) be the deleted minimum
and \(y\) the surviving minimum. Fathi's interlacing gives
\(0\le h_P(y)-h_Q(y)\le1\) for \(Q=P-x\) \cite[Theorem 6.3]{FathiGold}.
Since \((n+1)(H_P(y)-H_Q(y))=h_P(y)-h_Q(y)-H_Q(y)\) and
\(0\le H_Q(y)\le1\), the absolute normalized change on that coordinate
is at most \(1/(n+1)\). Fathi also uses insertion tails to compare
extension laws \cite[Proposition 5.3]{FathiGold}. For a nonchain
width-two poset of size at least five, Fathi proves that the same set of
at most two unordered pairs of elements supports balance certificates before
and after a suitable extremal deletion leaving a nonchain
\cite[Definition 6.1 and Theorem 6.15]{FathiGold}.
The orientations, order and root may differ.
Our bounds sum the expected-rank changes over all surviving elements,
for every choice of the deleted element at width at most two.

Theorem~\ref{thm:main}(2) proves the bound \((n-1)/(n+1)\) printed in
Conjecture 12.5(b) of \cite{AK}. For a least or greatest element,
Lemma~\ref{lem:max} and order reversal give exactly \((n-1)/(2(n+1))\).
For \(n>1\) this is half the printed constant, although the remark after
the conjecture says the printed bound is attained in those cases.
Deleting a greatest element leaves every surviving raw rank unchanged,
so the positive-part sum in part~(a) is zero.
The smaller bound for arbitrary deletions in width-two posets remains
open.

\newpage
\subsection{Research standard, status and verification}
The author's own published research and verification protocol is the
AI Assisted Mathematical Research Public Release Standard (AIM-R),
version 2.6, editorial edition 2 \cite{AIMR}. Both claims have candidate
status and remain provisional. The written proofs have received scoped AI examination.
Exact finite checks corroborate proof components. The assurance
statement gives the remaining verification needs, and the companion
report listed in Section~\ref{sec:support} maps each claim to its proof,
checks and review scope.

\subsection{AI assistance and actual human assessment}
Robert Barritz directed the research scope. AI assistance contributed
to proof development, finite checks, and manuscript preparation.
Participating AI reviewers examined the research proofs, including a
separate-context examination with limited prior exposure documented in
the supporting record. Claude (Anthropic) reviewed the proofs in private
Revision 7 and independently tested both statements of private Revision 12
using only the statements and their definitions. ChatGPT (OpenAI) adversarially
reviewed preparation edition~1's ZIP and the exact files of editions~2 and~9.
No qualified human mathematical examination of the universal proofs is recorded.

\subsection{Tools and computational resources}
The written arguments cover arbitrary size. The finite
corroboration used exact arithmetic in Python and direct enumeration of
small linear extensions. The couplings in the proof are existence
arguments using finite stationary laws.

\subsection{Reproducibility and supporting material}\label{sec:support}
Support archive: \texttt{deletion-bounds-width-two-support.zip}.\\
At its root are \texttt{VERIFICATION\_AND\_REPRODUCIBILITY.md}
and \texttt{README.md}. The report maps each claim to its proof and finite checks,
describes the review scope, and records the limits of the prior-art
search. The README gives the exact replay command.

\subsection{Reuse and declarations}
Original material in this article and its support archive is available under
CC0 1.0 Universal. Third-party material retains its existing terms.
See \texttt{LICENSE.md} at the root of the support ZIP.

\subsection{Corrections}
Direct comments to Robert Barritz via \url{https://tally.so/r/XxVr7O}.
Identify the version and affected statement, equation or section.
Substantive corrections to any released edition will be linked to that edition.

\end{document}